\documentclass[11pt,letterpaper,reqno]{amsart}
\usepackage[textwidth=463pt,textheight=655pt,left=77bp,top=85.2bp]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,tikz}
\usepackage{microtype}
\definecolor{adblue}{rgb}{0,0,0.7}
\definecolor{adpurple}{rgb}{0.36,0,0.36}
\usepackage[colorlinks=true,linkcolor=adblue,citecolor=adblue,urlcolor=adpurple,
 pdftitle={The number of tiles in a Dyck tiling},
 pdfauthor={Igor Pak and Daniel Soskin}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}
\allowdisplaybreaks[2]
\newcommand{\tiles}{\operatorname{tiles}}
\newcommand{\area}{\operatorname{area}}
\newcommand{\art}{\operatorname{art}}
\newcommand{\DyckFigureCup}[4]{%
  \draw[#1] (#2,0) .. controls (#2,{-#4}) and (#3,{-#4}) .. (#3,0);
  \fill[#1] (#2,0) circle[radius=1pt] (#3,0) circle[radius=1pt];}
\definecolor{dyckteal}{RGB}{0,93,111}
\definecolor{dyckrust}{RGB}{156,67,25}
\definecolor{dyckred}{RGB}{174,45,49}
\definecolor{dyckblue}{RGB}{39,93,151}

\title{The number of tiles in a Dyck tiling}
\author{Igor Pak}
\author{Daniel Soskin}
\date{}

\begin{document}
\begin{abstract}
We prove that the generating polynomial for cover-inclusive Dyck tilings
with a fixed lower boundary, counted by the number of tiles, depends only
on the associated rooted tree and not on its plane embedding. This proves
a conjecture of Kim, M\'esz\'aros, Panova and Wilson. The proof uses bounded
labelings of the tree and a local identity for nested cups, valid for every
pair of boundary values.
\end{abstract}
\maketitle

\section{Introduction}
\subsection{Main result}
A \emph{Dyck path of semilength $n$}, where $n\ge0$, is a lattice path
from $(0,0)$ to $(2n,0)$ with steps $U=(1,1)$ and $D=(1,-1)$, which stays
weakly above the horizontal axis. We identify a path with its word in
$U$ and $D$. We draw the square grid with its edges parallel to $U$ and $D$,
so its boxes are diamonds.

A \emph{Dyck tile} is a chain of boxes joined along edges whose centres,
read from left to right, trace a translated Dyck path. A single box
is allowed. The \emph{horizontal span} of a tile is the
interval from its leftmost to its rightmost point. A tiling is
\emph{cover-inclusive} if, whenever the centre of a box of one tile lies
vertically above the centre of a box of another tile, the horizontal
span of the upper tile is contained in that of the lower tile.

For Dyck paths $\lambda$ and $\mu$ of semilength $n$, with $\mu$
weakly above $\lambda$, let $\mathcal D(\lambda,\mu)$ be the set of
cover-inclusive Dyck tilings of the region between them. Write
\[
 \mathcal D(\lambda,*)=\bigcup_{\mu\text{ weakly above }\lambda}
                      \mathcal D(\lambda,\mu).
\]
For a tiling $T$, let $\tiles(T)$ be its number of tiles. For an
indeterminate $t$, define
\begin{equation}\label{eq:F-definition}
 F_\lambda(t)=\sum_{T\in\mathcal D(\lambda,*)}t^{\tiles(T)}.
\end{equation}
The empty tiling, obtained when $\mu=\lambda$, contributes $1$.

Match each down-step of $\lambda$ with the most recent unmatched
up-step. Draw each matched pair as a \emph{cup}, with its endpoints
at the positions of the two steps. These cups are either nested or
disjoint. They determine a rooted plane tree $\tau(\lambda)$ as follows.
There is one vertex for each cup and one additional root. The outermost
cups are the children of the root. The children of a cup are the maximal
cups strictly inside it, in their left-to-right order. Thus a rooted
plane tree is a rooted tree together with an order on the children of
each vertex.

\begin{thm}[{\cite[Conj.~1.3]{KMPW14}}{}]\label{thm:dyck-tree}
Let $\lambda$ and $\lambda'$ be Dyck paths. If $\tau(\lambda)$ and
$\tau(\lambda')$ are isomorphic as rooted trees after forgetting the
orders of their children, then
\[
 F_\lambda(t)=F_{\lambda'}(t).
\]
\end{thm}

Equivalently, the distribution of the number of tiles is unchanged when
the children at any vertex are reordered. We prove a local identity
which allows such a reordering while keeping the rest of the diagram
fixed.

\subsection{Background}\label{subsec:background}
The polynomials in \eqref{eq:F-definition} are related to
Kazhdan--Lusztig polynomials through bounded integer labelings of trees.
Lascoux and Sch\"utzenberger~\cite{LS81} gave such a formula for the
Grassmannian case. Shigechi and Zinn-Justin~\cite{SZJ12} expressed maximal
parabolic Kazhdan--Lusztig polynomials using Dyck strips, the tiles used
here, and related their construction to the Lascoux--Sch\"utzenberger
rule. Their tiling formulas have fixed lower and upper boundaries;
$F_\lambda(t)$ sums the corresponding tile generating polynomials over
all upper paths. Independently, Kenyon
and Wilson~\cite{KW11} introduced cover-inclusive Dyck tilings in their
study of pairing probabilities in the double-dimer model.

For a cup $c$, let $s_c$ be the number of cups contained in $c$, including
$c$ itself. A formula conjectured by Kenyon and Wilson and proved by
Kim~\cite{Kim12} gives
\begin{equation}\label{eq:tree-hook}
 F_\lambda(1)=\frac{n!}{\prod_c s_c}.
\end{equation}
This is the hook-length formula for increasing labelings of the rooted
tree: the root has label $0$, the other vertices have distinct labels
$1,\ldots,n$, and labels increase from parent to child. In particular,
the specialization $F_\lambda(1)$ depends only on the underlying rooted
tree.

The choice of statistic is essential. For a tiling $T$, let $\area(T)$
be the number of boxes in its region, and put
\[
 \art(T)=\frac{\area(T)+\tiles(T)}2.
\]
This is an integer, since every Dyck tile has an odd number of boxes.
Kim~\cite{Kim12} proved a $q$-hook formula for the generating polynomial
of $\art$ with the lower boundary fixed. Kim, M\'esz\'aros, Panova and
Wilson~\cite{KMPW14} gave a bijective proof using increasing tree labelings
and the $q$-hook formula of Bj\"orner and Wachs~\cite{BW89}. Their
conjecture asks for invariance of the number of tiles alone, as in
Theorem~\ref{thm:dyck-tree}.

There is also a product formula for the number-of-tiles generating
polynomial when the \emph{upper} boundary is fixed~\cite{Kim12}.
Its proof uses Hermite histories, which are Dyck paths with bounded
nonnegative integer labels on their steps. Further interpretations and
extensions to $k$-Dyck and symmetric Dyck tilings appear in~\cite{JK16}.
For the lower path $(UD)^n$, the tilings are also related to the Dyck
tableaux of Aval, Boussicault and Dasse-Hartaut~\cite{ABDH13};
see~\cite[$\S$4]{KMPW14}.

Subsequent work developed cover-inclusive Dyck tilings from both
representation-theoretic and bijective viewpoints. Fayers~\cite{Fay17}
proved recurrences for cover-inclusive and cover-expansive Dyck tilings
and gave another proof of the unweighted enumeration, corresponding here
to the specialization $F_\lambda(1)$. Shigechi~\cite{Shi20} studied in
detail the associated DTS and DTR bijections, increasing and decreasing
trees, Hermite histories, Dyck tableaux and tree-like tableaux. More
recently, Shigechi~\cite{Shi24} studied generating functions arising from
labeled rooted trees and Dyck tilings. The weight used there is different
from the statistic in \eqref{eq:F-definition}: a Dyck tile determined by
a Dyck path of semilength $k$ has weight $k+1$, rather than weight $1$.
Thus these generating functions do not give $F_\lambda(t)$ and do not
imply Theorem~\ref{thm:dyck-tree}.

\subsection{Proof outline}
A \emph{branch} at a vertex consists of one child and all its descendants.
It suffices to exchange two neighbouring branches. In $\S$\ref{sec:decorations},
we express the tile weight using decorations of the cups, and allow
arbitrary incoming and outgoing values at the ends of a diagram piece.
Keeping these two values is what makes a local replacement valid inside
a larger diagram.

In $\S$\ref{sec:rainbows}, we prove an identity for a single cup next to a
\emph{rainbow}, a family of nested cups. This identity allows every
cup diagram to be replaced by a linear combination of rows of single
cups. Two such rows can be exchanged. We complete this argument in
$\S$\ref{sec:main-proof}.

\smallskip

\section{Weighted cup diagrams}\label{sec:decorations}

We first recall the bounded-labeling description of Dyck tilings.
We then rewrite its weight in a form that permits local replacements.

\subsection{Bounded labels}
Fix $\lambda$ and $\mu$ as above. Write $\lambda(i)$ and $\mu(i)$ for
the heights of the paths after $i$ steps, and put
\[
 d_i=\frac{\mu(i)-\lambda(i)}2\qquad(0\le i\le2n).
\]
Thus $d_i$ is the number of boxes in column $i$, and
$d_0=d_{2n}=0$. We use the chord-labeling bijection of Shigechi and
Zinn-Justin~\cite{SZJ12}, in the form of~\cite[Prop.~4.1]{KMPW14}.
Here the chord of a cup is the horizontal segment joining the midpoints
of its two matched steps.

For fixed $\lambda,\mu$, this bijection assigns a nonnegative integer
$g_c$ to each cup $c$ of $\lambda$. Give the additional root label $0$; the labels weakly increase
from parent to child. If $c$ opens at step $p$ and closes at step $q$, then
\begin{equation}\label{eq:label-bound}
 0\le g_c\le\min_{p\le i<q}d_i.
\end{equation}
Indeed, the gap can only decrease at step $p$ and increase at step $q$,
so adding either adjacent outside column does not change this minimum.
The label $g_c$ counts the tiles above the chord which span both its
endpoints. Every labeling satisfying these conditions comes from exactly
one cover-inclusive tiling. The same bijection gives
\begin{equation}\label{eq:dyck-tile-weight}
 \tiles(T)=\area(T)-2\sum_cg_c
          =\sum_{i=1}^{2n}d_i-2\sum_cg_c.
\end{equation}

\subsection{Counters and endpoint weights}
For each cup $c$, put
$k_c=g_c-g_{\operatorname{parent}(c)}$, so $k_c\ge0$.
Mark the left endpoint of $c$ red if $\mu$ steps down there, and mark
its right endpoint blue if $\mu$ steps up there. Thus the marks record
exactly where $\lambda$ and $\mu$ take different steps.

Read the endpoints from left to right, starting with no available
counters. The counters are indistinguishable. They may be available
or reserved on a cup, according to the following rules.
\begin{itemize}
\item At the left endpoint of $c$, remove one available counter if the
endpoint is red. Then reserve $k_c$ available counters on $c$. If $r$
counters remain available, give the endpoint weight $t^r$.
\item At the right endpoint of $c$, add one available counter if the
endpoint is blue. If $s$ counters are now available, give the endpoint
weight $t^s$. Then return the $k_c$ counters reserved on $c$ to the
available supply.
\end{itemize}
Every removal and reservation must be possible. We call a choice of
marks and nonnegative reservations \emph{admissible} if these rules
can be followed. Its \emph{weight} is the product of the endpoint
weights. For the complete diagram, the final available supply must
also be zero.

We verify that admissible decorations with these zero boundary values
are in bijection with $\mathcal D(\lambda,*)$, and preserve the tile
weight. After step $i$, the available and reserved counters together
number $d_i$. A red mark decreases this number by one, a blue mark
increases it by one, and all other operations leave it unchanged.
The reservations along a chain of open cups telescope: their sum is
the label of the innermost cup. In particular, while $c$ is open, the
total reserved on $c$ and its ancestors is $g_c$. The bound
\eqref{eq:label-bound} ensures that each required reservation is possible.

Conversely, an admissible decoration determines $\mu$ by reversing
exactly the marked steps of $\lambda$. The height difference above
$\lambda$ is twice the total number of counters, so it is nonnegative.
The zero final supply ensures that $\mu$ ends at height zero. Summing
the reservations on each chain recovers the labels $g_c$. While $c$
is open, the total supply is at least $g_c$, which gives
\eqref{eq:label-bound}. These two constructions are inverse.

At either endpoint of $c$, the total reserved supply is $g_c$ when
the endpoint weight is charged. At the right endpoint, this charge
precedes the return of $k_c$. Thus the exponent contributed at step $i$
is $d_i-g_c$. Each cup has two endpoints, so the sum of all endpoint
exponents is exactly the right-hand side of
\eqref{eq:dyck-tile-weight}.

For example, let $\lambda=UDUDUD$ and $\mu=UUUDDD$. Endpoint $2$ is
blue and endpoint $5$ is red. The first and last cups must reserve
zero counters, while the middle cup can reserve zero or one. With
zero reserved, the counter contributes at endpoints $2,3,4$, giving
$t^3$. With one reserved, it contributes only at endpoint $2$, giving
$t$. Figure~\ref{fig:dyck-three-boxes} shows the two tilings.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=5.2mm,y=4mm,line join=round,line cap=round,font=\small]
\foreach \offset/\reserve in {0/0,56/1}{
 \begin{scope}[xshift=\offset mm]
  \node[font=\small] at (3,4) {Middle cup reserves $\reserve$};
  \fill[black!8] (1,1)--(2,0)--(3,1)--(4,0)--(5,1)--(3,3)--cycle;
  \draw[line width=.7pt] (0,0)--(1,1)--(2,0)--(3,1)--(4,0)--(5,1)--(6,0);
  \draw[line width=.7pt] (1,1)--(3,3)--(5,1);
  \ifnum\reserve=0 \draw (2,2)--(3,1)--(4,2); \fi
  \begin{scope}[xshift=-2.6mm,yshift=-4.5mm]
   \foreach \left/\right in {1/2,3/4,5/6}{\DyckFigureCup{black}{\left}{\right}{1.1}}
   \fill[dyckblue] (2,0) ++(-1.8pt,-1.8pt) rectangle ++(3.6pt,3.6pt);
   \fill[dyckred] (5,0) circle[radius=2pt];
   \foreach \p in {1,...,6}{
    \ifnum\reserve=0
     \pgfmathtruncatemacro{\charged}{(\p>=2)&&(\p<=4)}
    \else
     \pgfmathtruncatemacro{\charged}{\p==2}
    \fi
    \ifnum\charged=1 \node at (\p,-1.9) {$t$};
    \else \node[text=black!65] at (\p,-1.9) {$1$};\fi
   }
  \end{scope}
 \end{scope}}
\end{tikzpicture}
\caption{Tilings between $UDUDUD$ and $UUUDDD$. On each cup diagram the blue
square creates a counter and the red dot removes it. The factors below the
six endpoints multiply to $t^3$ on the left and $t$ on the right.}
\label{fig:dyck-three-boxes}
\end{figure}

\subsection{Local equivalence}\label{subsec:local-equivalence}
A \emph{cup diagram} is a finite collection of nested or disjoint cups
with distinct endpoints on a common line; the empty collection is allowed. For a cup diagram $P$ and
integers $a,b\ge0$, let $h_P(a,b)$ be the sum of the weights of its
admissible decorations which start with $a$ available counters and
end with $b$. The rules are those of the preceding subsection; there
are no reservations before or after the piece. Define
\begin{equation}\label{eq:boundary-series}
 H_P(x,y)=\sum_{a,b\ge0}h_P(a,b)x^ay^b,
\end{equation}
where $x$ and $y$ are formal variables. If $P$ has $m$ cups, at most
$m$ counters are created. Every reservation is therefore at most
$a+m$, and $h_P(a,b)$ is a polynomial in $t$. Also,
$h_P(a,b)=0$ unless $|b-a|\le m$. Thus
$H_P(x,y)\in\mathbb Q[t][[x,y]]$.

We write $P\equiv Q$ if $h_P(a,b)=h_Q(a,b)$ for all $a,b\ge0$.
Extend $h_P$, $H_P$ and $\equiv$ linearly to finite linear combinations
of diagrams with coefficients in the field $\mathbb Q(t)$ of rational
functions in $t$. Equality then means coefficientwise equality in
$\mathbb Q(t)[[x,y]]$. Write $PQ$ for the diagram formed by placing
$Q$ immediately to the right of $P$. To \emph{enclose} a diagram
means to add one new cup around all of it.

\begin{lemma}\label{lem:replacement}
Local equivalence is preserved by concatenation and by enclosure.
Consequently, an equivalent diagram may be substituted inside any
larger cup diagram.
\end{lemma}

\begin{proof}
For concatenation, the intermediate available supply gives
\begin{equation}\label{eq:concatenation}
 h_{PQ}(a,b)=\sum_{r\ge0}h_P(a,r)h_Q(r,b).
\end{equation}
The sum is finite by the bound $|r-a|\le m$ when $P$ has $m$ cups.
The assertion follows coefficientwise and extends by linearity.

For enclosure, fix the incoming and outgoing supplies $a,b$, the
red and blue marks $\epsilon,\delta\in\{0,1\}$ of the outer cup,
and its reservation $k$. The interior then starts with
$a-\epsilon-k$ counters and ends with $b-\delta-k$ counters.
Its weight is multiplied by
$t^{a-\epsilon-k}t^{b-k}$, the weights of the two outer endpoints.
Only choices with both interior supplies nonnegative are allowed.
There are finitely many such choices, and the factors from the outer
cup do not depend on the interior. Equivalent interiors therefore
give equal sums. Every larger diagram is built by repeated
concatenation and enclosure, proving the last assertion.
\end{proof}

When $P$ is the cup diagram of $\lambda$, write $h_\lambda=h_P$ and
$H_\lambda=H_P$. Let $[x^ay^b]$ denote extraction of the indicated
coefficient. The preceding bijection gives
\begin{equation}\label{eq:F-boundary}
 F_\lambda(t)=h_\lambda(0,0)=[x^0y^0]H_\lambda(x,y).
\end{equation}

\section{A single cup beside a rainbow}\label{sec:rainbows}

Let $L=UD$ be one cup, and let $R_m=U^mD^m$ be the rainbow of $m$
nested cups, for $m\ge0$. Thus $R_0$ is the empty diagram. For an
indeterminate $u$, write
\[
 [j]_u=1+u+\cdots+u^{j-1}\quad(j\ge1),\qquad [0]_u=0.
\]
We will use the following local identity over $\mathbb Q(t)$.

\begin{lemma}\label{lem:rainbow-cup}
For every $m\ge0$, we have
\begin{equation}\label{eq:rainbow-replacement}
 L R_m\ \equiv\ [m+1]_tR_m+
       t^{-m}[m+1]_{t^2}(R_{m+1}-R_m).
\end{equation}
\end{lemma}

For $m=2$, the identity reads
$t^2 L R_2\equiv(t^3-1)R_2+(1+t^2+t^4)R_3$.
The three diagrams are shown in Figure~\ref{fig:rainbow-three-pieces}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=4.3mm,y=4.2mm,line width=.7pt,line cap=round,font=\small]
\foreach \offset/\n/\shape/\name in {0/6/0/{L R_2},45/4/1/{R_2},82/6/2/{R_3}}{
 \begin{scope}[xshift=\offset mm]
  \draw[black!50,densely dashed] (.45,.28)--(.45,-2.0);
  \draw[black!50,densely dashed] (\n+.55,.28)--(\n+.55,-2.0);
  \node[anchor=east,inner sep=1pt] at (.35,-.95) {$a$};
  \node[anchor=west,inner sep=1pt] at (\n+.65,-.95) {$b$};
  \ifcase\shape
    \DyckFigureCup{dyckrust}{1}{2}{.8}
    \DyckFigureCup{black}{3}{6}{1.8}\DyckFigureCup{black}{4}{5}{.8}
  \or
    \DyckFigureCup{black}{1}{4}{1.8}\DyckFigureCup{black}{2}{3}{.8}
  \or
    \DyckFigureCup{black}{1}{6}{2.8}\DyckFigureCup{black}{2}{5}{1.8}
    \DyckFigureCup{black}{3}{4}{.8}
  \fi
  \node at ({(\n+1)/2},-3.1) {$\name$};
 \end{scope}}
\end{tikzpicture}
\caption{The diagrams $LR_2$, $R_2$ and $R_3$ in the local identity.
The dashed lines mark the incoming and outgoing available supplies $a,b$.}
\label{fig:rainbow-three-pieces}
\end{figure}

\begin{proof}
We first compute $H_m=H_{R_m}$. Index the cups by depth
$i=0,\ldots,m-1$, from the outermost to the innermost. An optional
red mark at depth $i$ contributes $t^ix$: the counter it removes is
part of the initial supply and has contributed at the $i$ earlier
left endpoints. An optional blue mark at depth $i$ contributes
$t^{i+1}y$: the new counter contributes at its own endpoint and at
the $i$ later right endpoints, and belongs to the final supply.

Each counter reserved at depth $i$ contributes $t^{2i}xy$, since
it is available at the $i$ outer endpoints on each side. Each counter
which remains available at the centre contributes $t^{2m}xy$.
These choices are independent. They determine the initial supply by
adding the red marks, the reservations and the counters at the centre;
the final supply is determined in the same way with blue marks in
place of red marks. Consequently,
\begin{equation}\label{eq:rainbow-series}
 H_m(x,y)=
 \frac{\prod_{i=0}^{m-1}(1+t^ix)(1+t^{i+1}y)}
      {\prod_{i=0}^{m}(1-t^{2i}xy)}.
\end{equation}
Each denominator is expanded as a geometric series in $xy$.
For $m=0$, this gives $H_0=1/(1-xy)$, since an empty diagram keeps
its entire initial supply. Figure~\ref{fig:rainbow-depth-one}
illustrates the contributions at depth $1$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=6.4mm,y=4.4mm,line width=.65pt,line cap=round,font=\small]
 \DyckFigureCup{black!65}{1}{6}{2.8}
 \DyckFigureCup{dyckteal,line width=1.1pt}{2}{5}{1.85}
 \DyckFigureCup{black!65}{3}{4}{.85}
 \foreach \p in {1,...,6}{\node[above=2pt] at (\p,0) {$\p$};}
 \node[anchor=east] at (.5,-3.45) {Red at $2$};
 \node[anchor=east] at (.5,-4.65) {Blue at $5$};
 \node[anchor=east] at (.5,-5.85) {Reserve at $2$, restore at $5$};
 \foreach \row in {-3.45,-4.65,-5.85}{
   \foreach \p in {1,...,6}{\fill[black!25] (\p,\row) circle[radius=.65pt];}}
 \foreach \p/\h in {1/-3.45,5/-4.65,6/-4.65,1/-5.85,6/-5.85}
   {\fill[black] (\p,\h) circle[radius=2pt];}
 \node[anchor=west,font=\footnotesize] at (6.65,-2.25) {Weight};
 \node[anchor=west] at (6.65,-3.45) {$t x$};
 \node[anchor=west] at (6.65,-4.65) {$t^2 y$};
 \node[anchor=west] at (6.65,-5.85) {$t^2xy$};
\end{tikzpicture}
\caption{One counter at the middle cup of $R_3$, of depth $i=1$.
Each row gives a separate choice. Large dots mark the endpoints where
the counter contributes a factor of $t$. A reserved counter returns
after endpoint $5$ has been charged.}
\label{fig:rainbow-depth-one}
\end{figure}

Now place $L$ to the left of a fixed decoration of $R_m$ whose initial
supply is $a$. Let $r$ be the number of counters available at the centre
of $L$, and let $\epsilon\in\{0,1\}$ indicate its red mark. If the
right endpoint is unmarked, $L$ reserves $a-r$ counters, so
$0\le r\le a$. Its initial supply is $a+\epsilon$ and its weight
is $t^{2r}$. If the right endpoint is blue, $L$ reserves $a-r-1$
counters, so $0\le r<a$. Its initial supply is $a-1+\epsilon$
and its weight is $t^{2r+1}$. Thus adjoining $L$ multiplies the
monomial $x^ay^b$ of this decoration by
\[
 (1+x)\left(\sum_{r=0}^{a}t^{2r}
               +\frac{t}{x}\sum_{r=0}^{a-1}t^{2r}\right).
\]
The second sum is empty when $a=0$. Summing these geometric series,
and noting that multiplication by $t^{2a}$ replaces $x$ by $t^2x$,
we obtain
\begin{equation}\label{eq:rainbow-leaf-series}
 H_{L R_m}=\frac{1+x}{1-t^2}
 \left[\left(1+\frac{t}{x}\right)H_m(x,y)
       -\left(t^2+\frac{t}{x}\right)H_m(t^2x,y)\right].
\end{equation}
The apparent negative power of $x$ cancels, since
$H_m(x,y)-H_m(t^2x,y)$ is divisible by $x$.

Set $z=t^m$. Cancelling consecutive factors in
\eqref{eq:rainbow-series} gives
\begin{align*}
 \frac{H_m(t^2x,y)}{H_m(x,y)}
 &=\frac{(1+zx)(1+tzx)(1-xy)}
        {(1+x)(1+tx)(1-t^2z^2xy)},\\
 \frac{H_{m+1}(x,y)}{H_m(x,y)}
 &=\frac{(1+zx)(1+tzy)}{1-t^2z^2xy}.
\end{align*}
Substitute the first ratio into \eqref{eq:rainbow-leaf-series} and
simplify. This gives
\[
 \frac{H_{L R_m}}{H_m}
 =[m+1]_t+[m+1]_{t^2}
   \frac{x+ty+(1+t)tzxy}{1-t^2z^2xy}.
\]
Subtracting $1$ from the second ratio gives $z$ times the last
fraction. Multiplication by $H_m$ now proves
\eqref{eq:rainbow-replacement}.
\end{proof}

\section{Proof of the main theorem}\label{sec:main-proof}

Let $L^j$ be a row of $j$ disjoint single cups, with $L^0=R_0$.
We first use Lemma~\ref{lem:rainbow-cup} to expand every diagram in
these rows. The exchange of two branches will then follow directly.

\begin{proof}[Proof of Theorem~\ref{thm:dyck-tree}]
We claim first that the rainbows $R_m$ and the rows $L^j$ span the
same space modulo $\equiv$, over $\mathbb Q(t)$. In one direction,
start with $R_0$. Lemma~\ref{lem:rainbow-cup} shows that left
concatenation by $L$ takes a linear combination of rainbows to another
such combination. Induction gives a rainbow expansion for every $L^j$.

For the converse, the coefficient of $R_{m+1}$ in
\eqref{eq:rainbow-replacement} is
$t^{-m}[m+1]_{t^2}\ne0$ in $\mathbb Q(t)$. Solve that identity for
$R_{m+1}$. If $R_m$ has an expansion in rows, so does $LR_m$, by
Lemma~\ref{lem:replacement}. The resulting expression gives a row
expansion for $R_{m+1}$. Starting with $R_0=L^0$ proves the claim.

We now prove by induction on the number of cups that every diagram
has an expansion in rows. The empty diagram does. Every nonempty
diagram is either the concatenation of two smaller nonempty diagrams,
or one outer cup enclosing a smaller diagram. In the first case,
expand both pieces in rows and use $L^iL^j=L^{i+j}$. In the second
case, expand the interior in rows, then expand those rows in rainbows.
Enclosing $R_m$ gives $R_{m+1}$, which again has a row expansion.
Lemma~\ref{lem:replacement} justifies each substitution.

Finally, let two neighbouring branches have row expansions
$\sum_i a_iL^i$ and $\sum_j b_jL^j$. Their concatenation in either
order is equivalent to
\[
 \sum_{i,j}a_ib_jL^{i+j}.
\]
By Lemma~\ref{lem:replacement}, the two branches may therefore be
exchanged while keeping the rest of the diagram fixed; see
Figure~\ref{fig:dyck-branch-swap}. Any two orders on the children
of a vertex are related by successive exchanges of neighbouring
children. Applying these exchanges at the vertices transforms any
plane embedding of a rooted tree into any other. Taking the coefficient
of $x^0y^0$ and using \eqref{eq:F-boundary} proves the theorem.

The proof takes place over $\mathbb Q(t)$, but its conclusion is an
equality of the polynomials $F_\lambda(t)$ and $F_{\lambda'}(t)$.
It therefore holds at every specialization of $t$, including those
where some intermediate rational coefficients have poles.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=3.6mm,y=3.4mm,line cap=round,line join=round,font=\small]
\foreach \offset/\swapped in {0/0,69/1}{
 \begin{scope}[xshift=\offset mm]
  \draw[black!65] (7.5,5.85)--(7.5,4.65);
  \draw[black!65] (7.5,4.65)--(2.5,3.1);
  \ifnum\swapped=0
   \def\chainpos{5.5}\def\forkpos{10.5}
   \def\chainstart{4}\def\forkstart{8}
  \else
   \def\chainpos{11.5}\def\forkpos{6.5}
   \def\chainstart{10}\def\forkstart{4}
  \fi
  \draw[dyckteal,line width=.9pt] (7.5,4.65)--(\chainpos,3.1)--(\chainpos,1.75);
  \draw[dyckrust,line width=.9pt] (7.5,4.65)--(\forkpos,3.1)
    --({\forkpos-1},1.75) (\forkpos,3.1)--({\forkpos+1},1.75);
  \foreach \p/\h in {7.5/5.85,7.5/4.65,2.5/3.1}{\fill (\p,\h) circle[radius=1.35pt];}
  \foreach \h in {1.75,3.1}{\fill[dyckteal] (\chainpos,\h) circle[radius=1.45pt];}
  \fill[dyckrust] (\forkpos,3.1) circle[radius=1.45pt]
     ({\forkpos-1},1.75) circle[radius=1.45pt] ({\forkpos+1},1.75) circle[radius=1.45pt];
  \node at (2.5,.85) {$L$};
  \node[text=dyckteal] at (\chainpos,.85) {$A$};
  \node[text=dyckrust] at (\forkpos,.85) {$B$};
  \DyckFigureCup{black!65}{1}{14}{4.45}
  \DyckFigureCup{black!65}{2}{3}{.8}
  \begin{scope}[shift={(\chainstart,0)}]
    \DyckFigureCup{dyckteal}{0}{3}{1.9}\DyckFigureCup{dyckteal}{1}{2}{.8}
  \end{scope}
  \begin{scope}[shift={(\forkstart,0)}]
    \DyckFigureCup{dyckrust}{0}{5}{2.8}\DyckFigureCup{dyckrust}{1}{2}{.8}
    \DyckFigureCup{dyckrust}{3}{4}{.8}
  \end{scope}
 \end{scope}}
 \node at (17.1,1.9) {$\longleftrightarrow$};
\end{tikzpicture}
\caption{Exchanging a chain $A$ and a fork $B$ at the same vertex.
The trees above and the cups below depict the same exchange.
The first child $L$ and the enclosing cup are fixed in both drawings.}
\label{fig:dyck-branch-swap}
\end{figure}
\textcolor{blue}{
\subsection*{AI disclaimer}
An initial draft of this paper was generated by Anthropic's Claude in
response to a single prompt.
That version was expanded and clarified by OpenAI's ChatGPT Astra Pro.
Other than this disclaimer, the authors made no other edits.
To be clear, the authors made no mathematical contribution
to the paper, made no effort to check the validity of
the results, and take no credit for obtaining them.
}

\end{document}